\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage[margin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{tikz}
\usepackage{xurl}

\usepackage[hidelinks,pdftitle={One clock instead of many: pooling memoryless waiting times},pdfauthor={David Robinson}]{hyperref}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\pre}{\prec}
\DeclareMathOperator{\Beta}{Beta}
\DeclareMathOperator{\Cov}{Cov}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newtheorem*{example}{Example}

\begin{document}
\title[One clock instead of many]{One clock instead of many: pooling~memoryless~waiting~times}
\author{David Robinson}
\email{zerosorry@proton.me}
\urladdr{https://zerosorry.org}
\thanks{ORCID: \href{https://orcid.org/0009-0007-5405-8960}{0009-0007-5405-8960}.}
\date{30 December 2026}
\begin{abstract}
We consider $r$ independent processes, each of which carries out its steps one after the other, with independent exponential durations whose rates may differ from step to step. We assume that no process explodes, and that a finite sequence of steps ends with one of infinite duration. For given times $t_1,\dots,t_r$ we construct a random interleaving of all steps, independent of the durations, that preserves the order within each process and the rate of every step and has the following property: if the interleaved steps are carried out one after the other, then the set of steps completed by time $t_1+\dots+t_r$ has the same law as the disjoint union of the sets that the separate processes have completed by the times $t_1,\dots,t_r$, respectively. Under a corresponding condition the result holds for steps indexed by countable linear orders, which leads to a representation of the running maxima of independent Brownian motions. We also prove two converses, one of which characterizes exponential waiting times, up to the first infinite one, among all non-explosive sequences of independent positive waiting times. Representing binomial counts by the numbers of survivors among independent exponential lifetimes, we derive a lower confidence limit for the reliability of a series system of independent components from independent binomial samples of arbitrary sizes. By a computer-assisted comparison with this limit we show that the Lindstrom--Madden limit with exact beta quantiles is conservative at confidence levels of $80\%$ and above. The main theorems are formalized in Lean~4.
\end{abstract}
\maketitle

\section{Introduction}

Suppose that two machines replace failed parts in a prescribed order. The lifetimes of the parts are independent and exponentially distributed, with rates that may differ from part to part, and whenever a list of parts is infinite, we assume that its total lifetime is almost surely infinite. We inspect the first machine after $x$ hours and the second one after $y$ hours, and we count the parts that have failed. Can the two counts also be obtained from a single machine that runs for $x+y$ hours? We show that this is possible in the following sense. For given $x$ and $y$ the two lists of parts can be interleaved at random, independently of all lifetimes, so that the numbers of failed parts from the two lists after $x+y$ hours have the same joint law as the two separate counts. The order within each list is preserved, and every part keeps its own rate. If a list is finite, however, the interleaved list has to be allowed to stop before all parts have been used.

If both lists are infinite, all rates are equal and $x,y>0$, this is a familiar property of the Poisson process: it suffices to take each part from the first list with probability $x/(x+y)$, independently of the others. When the rates vary from part to part, it is not clear in advance that a suitable random order exists, and constructing one is the main task of this paper.

The interleaving should not be confused with two other ways to combine the machines, in which the rates are added or averaged. If both machines run simultaneously, then the rate of the next failure is the sum of the two current rates. If they run for $x+y>0$ hours at the speeds $x/(x+y)$ and $y/(x+y)$, then the final counts have the correct joint law, but the pair of counts is a Markov chain whose total jump rate is the corresponding weighted sum of the current rates. The single machine, by contrast, uses one part at a time, and each part in use has its original failure rate.

\subsection{The pooling law}\label{sec:law}

We state the result for a more general class of processes, which we need for the application to Brownian motion. A \emph{clock} is a countable linearly ordered set $E$ of steps, carried out in the given order, with rates $r_e\ge0$. The durations $W_e$ of the steps are independent, and $W_e$ is exponential with rate $r_e$. Here a rate $0$ means that $W_e=\infty$, and it is allowed only at the last step, if there is one. We write
\[
  Z_e=\sum_{e'<e}W_{e'},\qquad A_e=Z_e+W_e,\qquad I_e=(Z_e,A_e)
\]
for the start, the end and the time interval of the step $e$, and we assume that almost surely
\begin{equation}\label{eq:ass}
  Z_e<\infty\ \text{ for every } e\in E,\qquad \sum_{e\in E}W_e=\infty .
\end{equation}
Thus every step begins after a finite time, and the clock runs forever. The main examples are infinite sequences of steps that do not explode, for which the number of completed steps is a pure birth process, and finite sequences that end with a step of rate $0$. We call both of them \emph{lists}. In a list every step has only finitely many predecessors, whereas the order of a general clock may be dense and need not have a first step. The set of steps that the clock has completed by time $t$ is $C_E(t)=\{e:A_e\le t\}$.

Now let $E$ and $F$ be independent clocks, and let $\pre$ be a linear order on the disjoint union $E\sqcup F$ that extends both given orders. If all steps are carried out in this order, then the set $C_\pre(t)$ of steps completed by time $t$ consists of those $g$ for which the durations of $g$ and of all steps before $g$ add up to at most $t$. We do not require that the merged order satisfies \eqref{eq:ass}. For example, a step that comes after a step of rate $0$ never begins, and therefore it never belongs to $C_\pre(t)$. Random sets of steps are regarded as random elements of $\{0,1\}^{E\sqcup F}$.

\begin{theorem}[Pooling]\label{thm:pool}
Let $x,y\ge0$. There is a random linear order $\pre$ on $E\sqcup F$ that extends both orders and is determined by one uniform random variable $U$, independent of all durations, such that
\[
   C_\pre(x+y)\quad\text{has the law of}\quad C_E(x)\sqcup C_F(y).
\]
The same holds for any finite number of independent clocks observed at times $t_1,\dots,t_r$ and the pooled process observed at time $t_1+\dots+t_r$, with one independent uniform variable for each additional clock.
\end{theorem}

The law of the order depends on the rates and on the observation times, and Theorem~\ref{thm:two} below shows that in general it cannot be chosen independently of the observation times. The simplest example of Theorem~\ref{thm:pool} is the following.

\begin{example}
Let both lists consist of a single step, followed by a step of rate $0$. The step $a$ of the first list has rate $1$, the step $b$ of the second one has rate $2$, and we take $x=y=\log2$, so that $a$ is completed with probability $\frac12$ and $b$ with probability $\frac34$. The construction in Section~\ref{sec:pool} gives the following distribution for the steps that come before the first step of rate $0$:
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
steps & $a$ & $a,b$ & $b,a$ & $b$\\
probability & $\frac19$ & $\frac29$ & $\frac49$ & $\frac29$\\
\bottomrule
\end{tabular}
\end{center}
To check that this order has the required property, note that $\PP(W_a\le2\log2)=\frac34$, $\PP(W_b\le2\log2)=\frac{15}{16}$ and $\PP(W_a+W_b\le2\log2)=\frac9{16}$. Hence the probabilities that both steps, only $a$, and only $b$ are completed by time $2\log2$ are
\[
  \Big(\frac29+\frac49\Big)\frac9{16}=\frac38,\qquad \frac19\cdot\frac34+\frac29\Big(\frac34-\frac9{16}\Big)=\frac18,\qquad \frac29\cdot\frac{15}{16}+\frac49\Big(\frac{15}{16}-\frac9{16}\Big)=\frac38 ,
\]
respectively. They agree with the products $\frac12\cdot\frac34$, $\frac12\cdot\frac14$ and $\frac12\cdot\frac34$ of the separate probabilities. The example also shows why the pooled process must be allowed to stop early: if $a$ and $b$ always came before the first step of rate $0$, then both would be completed with probability $\frac9{16}$ instead of $\frac38$.
\end{example}

Theorem~\ref{thm:pool} compares the two experiments at a single moment. In Theorem~\ref{thm:rest} we extend the identity in law to the remaining durations of all unfinished steps, so that the clocks can be separated after the observation and then continued independently. In Section~\ref{sec:rest} we apply this to the running maxima of independent Brownian motions, where the steps are densely ordered.

\subsection{Two converses}

Which processes can be pooled in this way? We test a process against the simplest possible partners, lists with a single exponential step, and we do not assume that its waiting times are independent. If the waiting times are independent and positive and the process does not explode, it turns out that pooling with every such partner is possible at all observation times only if the waiting times are exponential, up to the first infinite one.

Let $0=S_0\le S_1\le S_2\le\cdots$ be random times in $[0,\infty]$ that are strictly increasing as long as they are finite, and suppose that every bounded interval contains only finitely many of them. For $n\ge1$ we regard $S_n$ as the time at which the $n$-th step of the process is completed. The waiting times $S_{i+1}-S_i$, which we set to $\infty$ if $S_i=\infty$, need not be independent. A \emph{probe} of rate $\mu>0$ is a list, independent of the process, with a single exponential step of rate $\mu$, followed by a step of rate $0$. We say that the process \emph{can be pooled} with the probe at $(x,y)$ if there is a random sequence of labels, independent of the process and the probe, which selects the source of each successive step in such a way that the counts of completed steps in the pooled process at time $x+y$ have the joint law of the separate counts at times $x$ and $y$. The law of this sequence may depend on $\mu$, $x$ and $y$.

\begin{theorem}[Pooling with a probe]\label{thm:back}
The process can be pooled with the probe of every rate $\mu>0$ at all $x,y\ge0$ if and only if there are rates $\lambda_0,\lambda_1,\dots\ge0$ such that for every $n$ the time $S_n$ has the law of a sum of independent exponential waiting times of rates $\lambda_0,\dots,\lambda_{n-1}$. If the waiting times of the process are independent, they are then exponential with these rates, up to the first infinite one.
\end{theorem}

The independence of the waiting times has to be assumed in the last statement. For a fixed law of the labels the pooled counts depend only on the marginal laws of the times $S_n$, and in general these do not determine the joint law of the waiting times. For example, let $S_n$ be the $U$-quantile of the gamma law with shape $n$ and rate $1$, with the same uniform variable $U$ on $(0,1)$ for all $n\ge1$. Then the times $S_n$ have the same marginal laws as the arrival times of a Poisson process, but all waiting times are functions of the first one.

The second converse concerns the observation times. The order that we construct for Theorem~\ref{thm:pool} depends on $x$ and $y$, and one may ask whether a single random order can be correct for several pairs of observation times. We fix positive proportions of the observation times and vary their sum. For two or more lists with positive initial rates it turns out that a random order can be correct for two different positive sums only if all rates are equal. Here we consider lists only, since the numbers of completed steps of a general clock may be infinite.

\begin{theorem}[Two observation times]\label{thm:two}
Let $d\ge2$, let $p_1,\dots,p_d>0$ add up to $1$, and consider $d$ independent lists, that is, finite or infinite sequences as in Section~\ref{sec:law}, with positive initial rates. Suppose that the same random order of steps, independent of the durations, gives the correct joint law of the counts at the times $(p_1t,\dots,p_dt)$ for $t=t_1$ and also for $t=t_2$, where $0<t_1<t_2$. Then all rates of all lists are equal. Conversely, if all rates are equal, one random order gives the correct joint law of the counts at the times $(p_1t,\dots,p_dt)$ for all finite sets of $t\ge0$ together.
\end{theorem}

\subsection{Reliability of series systems}

The pooling law can be applied to a classical problem in reliability theory. Consider a system with $w_i$ components of type $i$, $i=1,\dots,k$, $k\ge1$, which functions if and only if all of its components do. To estimate its reliability, $n_i\ge1$ components of type $i$ are tested, and $s_i$ of these tests are successful. All tests are independent, with success probability $p_i\in[0,1]$ for type $i$. If the components of the system function independently of each other with the same probabilities, then the reliability of the system is
\[
    P=\prod_{i=1}^kp_i^{w_i},
\]
and we ask for a lower confidence limit for $P$. This problem goes back to Buehler~\cite{Buehler57}, who treated two binomial parameters. His method requires an ordering of all possible data. For small systems and a prescribed ordering the resulting limits can be computed with certified error bounds~\cite{Li26}. The following theorem gives an explicit limit for arbitrary sample sizes, and in it the exponents $w_i$ need not be integers.

\begin{theorem}[Lower confidence limits]\label{thm:rel}
Let $w_i>0$ be real numbers. Given the data, let $E_0,E_{ij}$ be independent standard exponential variables and
\[
   Z=\frac{E_0}{\min_is_i/w_i}+\sum_{i=1}^k\ \sum_{j=s_i+1}^{n_i}\frac{w_i}{j}\,E_{ij},
\]
with $Z=\infty$ if some $s_i=0$. For $0<\alpha<1$ let $L$ be the number with $\PP(Z>-\log L\mid\text{data})=\alpha$, and $L=0$ if $Z=\infty$. Then $\PP(L>P)\le\alpha$ for all $k$, $n_i$, $w_i$ and $p_i$.
\end{theorem}

If all $s_i\ge1$, then $Z$ is, given the data, a finite sum of independent exponential variables with known rates, and $L$ can be computed by inverting its tail function. For the proof we represent the binomial counts by the numbers of survivors among independent exponential lifetimes and apply Theorem~\ref{thm:pool} to the times between successive failures.

The formula has precedents in two special cases. First, suppose that all $w_i=1$ and all $s_i\ge1$. Then $e^{-Z}$ has the law of a product of independent beta variables, namely one with the law $\Beta(s_i+1,n_i-s_i)$ for each type with $s_i<n_i$ and one with the law $\Beta(\min_is_i,1)$. Products of this form are used in the beta product confidence procedure of Fay, Brittain and Proschan~\cite{FBP13} for a survival curve, see also~\cite[Section~5.2]{FMG26}. They prove coverage for continuous failure times under progressive type II censoring in a single sample, where the numbers at risk decrease. Our samples are separate, and the same number at risk can occur several times. Second, suppose that all tests are successful. Then $L=\alpha^{\max_i(w_i/n_i)}$. For $w_i=1$ this limit goes back to Mirnyi and Solovyev~\cite{MS64}, as reported in~\cite{GPU99}. For repeated components it can be found in~\cite[Table~5]{RD84} and in Soms~\cite[Theorem~3.1]{Soms84}, and according to~\cite[(27)--(29)]{Hryniewicz10} Pavlov~\cite{Pavlov82} obtained a corresponding formula for systems with a convex cumulative risk. Savonik~\cite[p.~106]{Savonik23} mentions a theorem of Skopa and Hunderych from 2008, which gives a lower limit for $\prod_ip_i$ in terms of the roots of Clopper--Pearson equations. We were not able to consult their article.

Another way to combine the tests is to replace every unknown $p_i$ by an independent variable $T_i$ with the law $\Beta(s_i,n_i-s_i+1)$, or by $T_i=0$ if $s_i=0$. The reason for this choice is that the $\alpha$-quantile of $T_i$ is the one-sided Clopper--Pearson lower confidence limit for $p_i$. Let $L'$ be the $\alpha$-quantile of $\prod_iT_i^{w_i}$. In the reliability literature this is known as the fiducial limit. Gnedenko, Pavlov and Ushakov~\cite[Section~7.6.4]{GPU99} describe it, compare it for tests without failures with the larger limit of Mirnyi and Solovyev, and note that for more than one type a general proof of its coverage is missing. For two types $L'$ is also the lower limit given by the melding procedure of Fay, Proschan and Brittain~\cite{FPB15} for the parameters $1-p_1$ and $p_2$, since $P$ decreases in the first and increases in the second. Fay, Proschan and Brittain conjectured that melded limits are conservative whenever the one-sample limits are conservative and nested. Frey and Zhang~\cite{FZ24} gave a counterexample for a difference of medians. For the difference, the ratio and the odds ratio of two binomial parameters, on the other hand, extensive calculations for one-sided limits at level $95\%$ with sample sizes up to $100$ did not reveal any failure~\cite[Section~6]{FPB15}, see also~\cite[Section~5.1]{FMG26}. Bayesian limits for products of binomial parameters were studied by Springer and Thompson~\cite{ST66}.

For products of powers of binomial parameters Theorem~\ref{thm:rel} settles the question: the limit $L'$ is conservative for all $k$, $n_i$, $w_i$ and $p_i$, because it never exceeds $L$. If some $s_i=0$, then $L'=L=0$. Otherwise $-\log T_i$ has the law of a sum of independent exponential variables with rates $s_i,s_i+1,\dots,n_i$, so $L'$ is obtained in the same way as $L$, with
\[
   Z'=\sum_{i=1}^k\ \sum_{j=s_i}^{n_i}\frac{w_i}{j}\,E_{ij}
\]
in place of $Z$, where the $E_{ij}$ are independent standard exponential variables. To compare the two, choose a type $a$ for which $w_a/s_a$ is largest and take $E_0=E_{a,s_a}$ in $Z$. Then $Z'-Z=\sum_{i\ne a}(w_i/s_i)E_{i,s_i}\ge0$. Hence $L'\le L$, and Theorem~\ref{thm:rel} gives $\PP(L'>P)\le\alpha$.

A general theorem is available for life tests, in which one observes failure times instead of counting successes. Suppose that the components have independent exponential lifetimes and that the test of each type is stopped at a positive number of failures prescribed for this type. Then the upper fiducial limit for a function of the failure rates is conservative if the function is convex in the logarithms of the rates. This was shown by Pavlov~\cite[Theorem~3]{Pavlov81}, see also~\cite[Sections~8.5.2 and~8.7.4]{GPU99}, and it applies to the cumulative risk of a series system. The proof rests on the fact that the products of the failure rates and the corresponding total times on test are independent gamma variables whose laws do not depend on the rates. Binomial counts provide no such pivot, and we need a different argument.

Theorem~\ref{thm:rel} also has a consequence for rare failures. In this case the numbers of failures are approximately Poisson distributed, and $-\log P$ is approximately a weighted sum of their means. To make this precise, let $c_i>0$ and $\theta_i\ge0$ be fixed, let $w_i=c_in_i$ and $p_i=1-\theta_i/n_i$, and let $n_i\to\infty$. Given $x_i$ failures of type $i$, the variable $Z$ then converges in law to
\[
   \max_ic_i\,E_0+\sum_{i=1}^kc_iG_i ,
\]
where the $G_i$ are independent of each other and of $E_0$ and have gamma laws with shape $x_i$ and scale $1$ ($G_i=0$ if $x_i=0$). We denote this variable by $Z_\infty$. For independent Poisson counts $x_i$ with means $\theta_i$, Theorem~\ref{thm:rel} and Fatou's lemma imply that the $(1-\alpha)$-quantile of $Z_\infty$ is less than $\sum_ic_i\theta_i$ with probability at most $\alpha$. This upper confidence limit for a weighted sum of Poisson means was derived by Chen et al.~\cite[(5.3)]{Chen26} from a fiducial argument in the context of importance sampling for event rates. In their derivation the exponential variable corresponding to $E_0$ has the largest possible weight, here $\max_ic_i$. Johns tabulated upper limits for weighted sums of two Poisson means, see~\cite[Section~4]{HS80}. The limit of Fay and Feuer~\cite{FF97} for directly standardized rates uses a single gamma variable with the mean and the variance of $Z_\infty$, and it is not always conservative~\cite{Nonomiya26}.

For the limit of~\cite{Chen26} the bound on the error probability can also be deduced from~\cite[Theorem~1]{VT26} by a similar passage to the limit. Put $M=\max_ic_i$, take $n>\max_i\theta_i$ independent tests of each type with failure probabilities $\theta_i/n$, and assign the score $1-c_i/M$ to a failure and the score $1+c_i\theta_i/(M(n-\theta_i))$ to a success of type $i$. These scores are nonnegative and have expectation $1$. For fixed numbers $x_i$ of failures, the statistic $K$ of~\cite{VT26} tends to $\PP(Z_\infty\ge\sum_ic_i\theta_i)$.

We now turn to a simpler limit, which is attributed to Lindstrom and Madden. Let $R=\prod_i(s_i/n_i)^{w_i}$ be the plug-in estimate of the reliability, and let $\Beta^{-1}_\alpha$ denote the lower $\alpha$-quantile of a beta distribution. Suppose first that all $w_i=1$. If some type has no successes, the limit is $0$. Otherwise the idea is to treat the system as if it had been tested as a whole $n=\min_in_i$ times with $n(1-R)$ failures, which gives the limit $\Beta^{-1}_\alpha(nR,\,n(1-R)+1)$. For positive integers $w_i$ Soms~\cite{Soms84} proposed
\begin{equation}\label{eq:soms}
   B=\min_i\Big[\Beta^{-1}_\alpha\big(n_iR^{1/w_i},\ n_i(1-R^{1/w_i})+1\big)\Big]^{w_i},
\end{equation}
with $B=0$ if $R=0$. The effective numbers of failures $n_i(1-R^{1/w_i})$ need not be integers. In this case we use real beta parameters as in~\cite{HS80}. Earlier accounts also allow interpolation between tabulated limits. If all $w_i=1$, $\alpha\le\frac12$ and $R>0$, then the minimum is attained at the smallest $n_i$, so that \eqref{eq:soms} is the Lindstrom--Madden limit. For $R<1$ this follows from Lemma~\ref{lem:small}, and for $R=1$ the terms are $\alpha^{1/n_i}$. For $R=0$ both limits are $0$ by definition.

Lipow and Riley~\cite{LR59} used the method of Lindstrom and Madden for a part of their tables, see~\cite[Section~4]{HS80}, and Lloyd and Lipow~\cite{LL62} described it as a heuristic, see~\cite[Section~6]{Hryniewicz10}. Section~6.3 of the guideline~\cite{RD84} also takes a minimum over the types. There the limit for each effective number of failures is obtained from tables or, for $n_i>50$, from an approximate formula. The guideline refers to work of Krol in its Appendix~3 and mentions a justification in two special cases. The version with exact beta quantiles is given in~\cite[(7.55)--(7.59)]{GPU99}, where the formula is also used for real $w_i>0$ \cite[(7.150)]{GPU99}, and in~\cite[(47)--(50)]{Hryniewicz10}. We do not consider the different extension to repeated components in~\cite[Section~3]{RD84}, which uses a single binomial test with $\min_i(n_i/w_i)$ trials and the estimate $R$.

\begin{theorem}[Coverage of the Lindstrom--Madden limit]\label{thm:lm}
Let the $w_i$ be positive integers and $0<\alpha\le\frac15$. The limit \eqref{eq:soms} satisfies $B\le L$ for all data. Hence $\PP(B>P)\le\alpha$ for all $k$, $n_i$, $w_i$ and $p_i$.
\end{theorem}

In other words, the limit \eqref{eq:soms} is conservative at all confidence levels of $80\%$ and above, and at these levels it never exceeds $L$. The same proof works for real $w_i>0$. For larger $\alpha$, however, both statements can fail. For $n=(1000,2000)$, $s=(1000,1998)$ and $w=(1,1)$ we have $B>L$ at $\alpha=0.4$, and in the example at the end of Section~\ref{sec:rel} we have $\PP(B>P)>\alpha$ for $\alpha=0.479$. We do not know the optimal bounds on $\alpha$ for the two statements.

\begin{example}
The following table compares the three limits at confidence level $95\%$. In the last row the system has two components of the first type. We also list the rates of the exponential summands of $Z$, so that $L$ can be checked by hand.
\begin{center}\small
\begin{tabular}{@{}llllllll@{}}
\toprule
$n$ & $s$ & $w$ & $R$ & rates in $Z$ & $L$ & $B$ & $L'$\\
\midrule
$(10,15,20)$ & $(10,15,20)$ & $(1,1,1)$ & $1$ & $10$ & $0.7411$ & $0.7411$ & $0.6279$\\
$(20,30,40)$ & $(19,29,40)$ & $(1,1,1)$ & $0.9183$ & $19,\,20,\,30$ & $0.7495$ & $0.7410$ & $0.6945$\\
$(30,50)$ & $(29,49)$ & $(2,1)$ & $0.9158$ & $14.5,\,15,\,50$ & $0.7086$ & $0.7011$ & $0.6924$\\
\bottomrule
\end{tabular}
\end{center}
\end{example}

Whether the Lindstrom--Madden limit is conservative has been discussed since the 1970s. To describe the known results, let all $w_i=1$, let $n=\min_in_i$, and let $I_x(a,b)$ be the distribution function of $\Beta(a,b)$ at $x$. Sudakov~\cite{Sudakov74} gave an argument for the inequality
\[
   \PP(R\ge r)\le I_P\big(nr,\,n(1-r)+1\big)\qquad\text{for all }r\in(0,1]\text{ and all }p_i ,
\]
which, if valid, would make the limit conservative at every level. Harris and Soms~\cite{HS80,HS81} proposed extensions, but later they found that a lemma used in these arguments is false, and they gave examples in which the inequality itself fails~\cite{HS84,HS91}. They did establish the inequality for those values of $r$ that belong to data with failures only in the smallest sample, as long as the number of these failures does not exceed a computable bound~\cite[Theorem~4.1]{HS84}. This theorem also corrects a criterion of Winterbottom~\cite{Winterbottom74}. For repeated components Soms~\cite[Theorem~3.2]{Soms84} proved a corresponding result under a more restrictive condition on the data. In view of numerical examples Harris and Soms still thought it ``reasonable to conjecture'' that the inequality holds for the values ``likely to arise in practice''~\cite[Section~5]{HS84}, and for repeated components Soms~\cite[p.~11]{Soms84} wrote that ``more work is needed to ascertain the region of validity''. For two types and large samples Zheng and Jiang~\cite[Theorem~2.1]{ZJ92} determined the limit of the coverage probability, where fractional numbers of failures are treated by interpolation. If the success probabilities are fixed and lie strictly between $0$ and $1$, and if $n_2/n_1$ converges, this limit is at least $1-\alpha$ for $\alpha<\frac12$ and at most $1-\alpha$ for $\alpha>\frac12$.

Related work had appeared in the Russian literature. For rare failures, where the counts are approximately Poisson, Bol'shev and Loginov~\cite{BL66} studied limits for equal $n_i$, see~\cite{GPU99}. According to~\cite[Section~5]{Hryniewicz10}, this was extended to arbitrary $n_i$ by Pavlov~\cite{Pavlov73} and Sudakov~\cite{Sudakov74}. The monograph~\cite{GPU99} cites Sudakov and Pavlov~\cite{Pavlov73} in support of the method. If the components are highly reliable, the number of types and the sample sizes are large, and the level is above $50\%$, it also gives an argument based on a normal approximation~\cite[(7.134)--(7.142)]{GPU99}. Hryniewicz~\cite[Section~6]{Hryniewicz10}, with reference to~\cite{GPU99}, reports that the method has been proved to give exact confidence intervals for many simple structures. The counterexamples show, however, that for series systems this cannot hold at every level. Harris and Soms~\cite[Section~4]{HS80} attribute to Pavlov the ordering of the data by the statistic $\sum_i(1-s_i/n_i)$. We were unable to consult his paper~\cite{Pavlov73} or his later article~\cite{Pavlov92} on series systems.

Theorem~\ref{thm:lm} implies that Sudakov's inequality is true whenever its right side, which we denote by $\beta$, is less than $\frac15$. To see this, let $\beta<\alpha\le\frac15$. If $R\ge r$, then $B\ge\Beta^{-1}_\alpha(nr,n(1-r)+1)>P$ by Lemma~\ref{lem:small} and the monotonicity of the quantile in $r$. Hence $\PP(R\ge r)\le\PP(B>P)\le\alpha$, and the claim follows by letting $\alpha$ decrease to $\beta$. We know of no earlier proof for $\beta<\frac15$ that covers all sample sizes and counts. We could consult only the abstract of the later article by Soms~\cite{Soms89}, which does not mention such a result.

The R package~\cite{serieslcb} implements the Lindstrom--Madden method for $w_i=1$ together with several other approximate limits.

\subsection{Related work}

\emph{Pooling.} In our construction a step $e$ of the first clock precedes a step $f$ of the second one with the probability $\theta_{ef}$ defined in~\eqref{eq:theta}. The proof relies on the monotonicity of $\theta_{ef}$ in $e$ and in $f$ (Lemma~\ref{lem:mono}). For finitely many steps with positive rates this follows from Efron's monotonicity theorem for sums of independent log-concave variables~\cite{Efron65}, see also~\cite[Section~6]{SW14}, and the general case follows by approximation. A discrete analogue of $\theta_{ef}$ appears in Weber's work on tandem queues~\cite[pp.~731--732]{Weber92}, namely the conditional probability that the first of two geometric service times of a customer reaches a given threshold when their sum is known. For finite lists Theorem~\ref{thm:pool} amounts to an identity for divided differences of exponential functions, which we state in the remark at the end of Section~\ref{sec:pool}. For background on divided differences see~\cite{deBoor05,DP06}.

For log-concave counts a result of a similar kind follows from Harper's product theorem for ranked posets~\cite{Harper74} (with a corrected proof in~\cite{Williams24}). Its version for weighted posets~\cite[Theorem~4.6.2]{Engel97} implies that two independent counts with log-concave laws on intervals can be read off a single random order of steps, stopped at an independent rank. In Theorem~\ref{thm:pool}, on the other hand, the durations and the observation time determine where to stop, and the counts need not be log-concave.

The closest construction we know is that of Vlassis and Thomas~\cite{VT26}, who use it to prove Gaffke's conjecture~\cite{Gaffke05}. They insert one index at a time to construct a mixture of chain measures that stochastically dominates a product law. Our choice of $\theta_{ef}$ and the proof of its monotonicity follow the same ideas. Except in a degenerate case, they express the probability that at least $j$ indices of a chain precede the new one as the fraction of a weighted integral on one side of a threshold~\cite[(10), (11), (13)]{VT26}, and they show that it is monotone in $j$ by comparing translates of a log-concave density~\cite[(14)--(16)]{VT26}. Their insertion preserves the order of the indices that are already present, but it may place a new index before an earlier one from the same list. For this reason repeated insertion need not preserve the order within the second of two lists with varying rates.

If the rates do not vary within a list, however, Theorem~\ref{thm:pool} can be derived from~\cite{VT26}. Although this is not stated there, the calculation following~(20) in~\cite{VT26} shows that the mixture is equal to the product law if the lower support point of every variable is $0$. Suppose that all steps of the $k$-th list have the same rate $\lambda_k>0$. For large $N$ take $\lfloor Nt_k\rfloor$ independent trials of each type $k$ with success probability $\lambda_k/N$, which gives $m$ trials in total, and assign the value $N/\lambda_k$ to a success and the value $0$ to a failure, so that every trial has mean $1$. If the trials are arranged in a chain with the types $k_1,\dots,k_m$, then the chain measure is the law of its longest initial segment $\{1,\dots,j\}$ with
\[
   \sum_{i=1}^{j}\frac{E_i}{\lambda_{k_i}}\le\frac{E_0+E_1+\dots+E_m}{N},
\]
where the $E_i$ are independent standard exponential variables. As $N\to\infty$, the numbers of successes of the $r$ types converge in law to independent Poisson variables with means $\lambda_kt_k$. The right side tends to $t_1+\dots+t_r$ in probability, and the random order of the types converges in law along a subsequence. The $i$-th trial of type $k$ in the order can be regarded as the $i$-th step of the $k$-th list, because all steps of this list have the same rate. Steps that do not occur in the limit are placed at the end.

A related equivalence for equal rates is known in queueing theory. When a fixed batch of independent exponential jobs of equal rate is served, the set of jobs completed at any fixed time has the same law under processor sharing as under service in random order. For the queue with general independent interarrival times and exponential service times of equal rate, Cohen~\cite{Cohen84} proved a relation between the laws of the sojourn time under processor sharing and of the waiting time under random order of service. Borst, Boxma, Morrison and N\'u\~nez Queija~\cite{BBMN03} gave a direct proof by coupling the departure of a tagged job under processor sharing with its start of service under random order of service, where one additional job is initially in service.

\emph{Dense orders.} Processes that pass through a countable, possibly dense order of exponential intervals go back to L\'evy~\cite{Levy51}. In one of his examples the order is itself random and is drawn before the durations. Fontes and Mathieu~\cite{FM08} construct such processes from Poisson points. The classical representation of the running maximum that we use in Section~\ref{sec:rest} can be found in~\cite{PitmanCSP}. Pitman and Yor~\cite[Theorem~5.1]{PY86} build one Brownian motion from two reflected ones by joining their excursions, but there the two local times agree at the corresponding splitting times, while in our construction the two maxima are independent.

\emph{Tail comparisons.} In a certain limit the inequality $B\le L$ of Theorem~\ref{thm:lm} reduces to a known comparison of weighted sums of exponential variables. Let all $w_i=1$ and $n=\min_in_i$, and let the $n_i$ tend to infinity in fixed proportions while the numbers of failures are fixed. If $\alpha\le\frac12$ and the limit of $n(1-R)$ is an integer, then $-n\log B$ and $-n\log L$ tend to upper quantiles of two weighted sums of independent standard exponential variables, and the weight vector for $B$ majorizes the one for $L$. Diaconis and Perlman~\cite{DiP90} conjectured, more generally for independent, identically distributed gamma variables, that the distribution functions of two sums whose weight vectors are ordered by majorization cross exactly once, unless these vectors are permutations of each other. Yu~\cite{Yu17} proved this if the common shape parameter is at least $1$, which includes the exponential case. Hence the limit of $-n\log B$ is at least the limit of $-n\log L$ for all sufficiently small $\alpha$, but how small $\alpha$ has to be depends on the data.

\emph{Characterizations.} Among renewal processes the Poisson process has been characterized by superposition and by thinning~\cite{Samuels74,Vidmar18}. Theorem~\ref{thm:back}, in contrast, assumes no renewal property and uses only the counts at the observation times.

\subsection{Organization and formalization}

Theorem~\ref{thm:pool} is proved in Section~\ref{sec:pool}. Section~\ref{sec:rest} treats remaining durations and Brownian maxima, in Sections~\ref{sec:back} and~\ref{sec:two} we prove the two converses, and in Section~\ref{sec:rel} the results on reliability. Theorems~\ref{thm:pool} to~\ref{thm:lm} and Theorem~\ref{thm:rest} are formalized in Lean~4, and Appendix~\ref{sec:lean} specifies the scope of the formalization. One inequality in the proof of Theorem~\ref{thm:lm} requires a finite calculation with rational numbers, which is described in Appendix~\ref{app:lattice}.

\section{Proof of the pooling law}\label{sec:pool}

We first consider two clocks $E$ and $F$. We write $I_e=(Z_e,A_e)$ for the intervals of the steps $e\in E$ and $B_f$ for the completion times of the steps $f\in F$. The idea of the construction is to let $e$ precede $f$ with a suitable probability $\theta_{ef}$ and to use the same uniform variable for all pairs $(e,f)$. The monotonicity of $\theta_{ef}$ in $e$ and in $f$ then ensures that these decisions define a linear order.

\subsection*{The comparison} Let $a_e(s)=\PP(s\in I_e)$ be the \emph{occupation probability} of the step $e$ at time $s$. If $r_e>0$, conditioning on $Z_e$ gives
\begin{equation}\label{eq:occ}
   a_e(s)=\EE\big[e^{-r_e(s-Z_e)}\one_{\{Z_e<s\}}\big]=\frac{u_e(s)}{r_e}
\end{equation}
for $s>0$, where $u_e$ is a density of $A_e$. If $r_e=0$, then $a_e(s)=\PP(Z_e<s)$. In both cases $0<a_e(s)\le1$ for $s>0$. To see that $a_e(s)$ is positive, recall that $Z_e$ is almost surely finite. We can therefore choose finitely many predecessors of $e$ so that the durations of all other predecessors add up to less than $s/2$ with positive probability. The chosen durations are exponential variables, so their sum is also less than $s/2$ with positive probability. Since the two sums are independent, $\PP(Z_e<s)>0$. Let $b_f$ be the occupation probabilities for the clock $F$. We put $T=x+y$, assume that $T>0$, and define
\begin{equation}\label{eq:theta}
   \theta_{ef}=\frac{\int_0^x a_e(s)\,b_f(T-s)\,ds}{\int_0^T a_e(s)\,b_f(T-s)\,ds}.
\end{equation}

\begin{lemma}\label{lem:mono}
$\theta_{ef}$ is nonincreasing in $e$ and nondecreasing in $f$.
\end{lemma}
\begin{proof}
Let $e<e'$. We show that $a_{e'}/a_e$ is nondecreasing on $(0,\infty)$. This is sufficient, since cross-multiplication and comparison at $s\le x<s'$ then show that the interval $(0,x]$ carries at most as large a fraction of the mass of $a_{e'}(s)b_f(T-s)$ as of the mass of $a_e(s)b_f(T-s)$. The second claim follows by exchanging the two clocks and their observation times, which replaces $\theta_{ef}$ by $1-\theta_{ef}$.

Suppose first that $e'$ has finitely many predecessors. Up to a constant factor $a_e$ is the convolution $G$ of the functions $\varphi_r(s)=e^{-rs}\one_{\{s\ge0\}}$ over the rates $r$ of $e$ and of its predecessors, and $a_{e'}$ is obtained from $G$ by further convolutions of this kind. If $G$ is log-concave on $(0,\infty)$, then
\[
   \frac{(G*\varphi_r)(s)}{G(s)}=\int_0^s e^{-ru}\,\frac{G(s-u)}{G(s)}\,du
\]
is nondecreasing in $s$, since $G(s-u)/G(s)$ is. It follows that the derivative of $\log(G*\varphi_r)$, which is $G/(G*\varphi_r)-r$, is nonincreasing, so that $G*\varphi_r$ is again log-concave. Since the functions $\varphi_r$ themselves are log-concave, the claim follows by induction.

In general, we exhaust the set of predecessors of $e'$ by increasing finite sets that contain $e$. The corresponding partial sums increase to $Z_e$ and $Z_{e'}$, and neither of these has an atom at a point $s>0$, because it is zero or contains an independent continuous summand. Since the integrand in \eqref{eq:occ} is bounded by one, the functions converge at every $s>0$, and the inequality $a_{e'}(s')a_e(s)\ge a_{e'}(s)a_e(s')$ for $s<s'$ passes to the limit.
\end{proof}

\subsection*{The order} Let $U$ be uniform on $(0,1]$ and independent of all durations. Within $E$ and within $F$ we keep the given orders, and for $e\in E$, $f\in F$ we put
\begin{equation}\label{eq:order}
    e\pre f \iff U\le\theta_{ef},\qquad\text{otherwise } f\pre e .
\end{equation}
By Lemma~\ref{lem:mono}, $e'\pre f$ implies $e\pre f$ for $e<e'$, and $e\pre f$ implies $e\pre f'$ for $f<f'$. Hence \eqref{eq:order} defines a linear order on $E\sqcup F$, and in this order $e$ precedes $f$ with probability $\theta_{ef}$. For $T=0$ any fixed order will do.

\begin{proof}[Proof of Theorem~\ref{thm:pool} for two clocks] Let $e\in E$ and $f\in F$. If both steps are completed in the pooled process, then $A_e+B_f\le T$. The triangle described by this inequality consists of the rectangle $A_e\le x$, $B_f\le y$, on which both steps are completed in the separate observations, and of two corners (Figure~\ref{fig:corners}). We will show that within the triangle the step $f$ remains unfinished in the pooled process with the same probability as the upper left corner, and $e$ with the same probability as the lower right corner. Almost surely at most one of the two steps remains unfinished there, and in each case this is decided by the comparison with a single step of the other clock. The probabilities $\theta_{ef}$ are chosen accordingly.

\begin{figure}[ht]
\begin{tikzpicture}[scale=0.62]
  \fill[blue!12] (0,0) rectangle (3,5);
  \fill[orange!35] (0,5) -- (3,5) -- (0,8) -- cycle;
  \fill[teal!30] (3,0) -- (8,0) -- (3,5) -- cycle;
  \draw[->] (0,0) -- (9,0) node[below] {$A_e$};
  \draw[->] (0,0) -- (0,8.7) node[left] {$B_f$};
  \draw[thick] (8,0) -- (0,8);
  \draw (3,0) node[below] {$x$} -- (3,5) -- (0,5) node[left] {$y$};
  \node[below] at (8,0) {$T$}; \node[left] at (0,8) {$T$};
  \node[align=center] at (1.5,2.5) {\small $A_e\le x$\\[2pt]\small $B_f\le y$};
  \node[right] at (4.3,6.4) {\small same probability as $N_f$: $f$ unfinished};
  \draw[->] (4.25,6.4) -- (0.9,6.0);
  \node[right] at (6.3,3.2) {\small same probability as $N_e$: $e$ unfinished};
  \draw[->] (6.25,3.2) -- (4.4,1.7);
\end{tikzpicture}
\caption{Within the triangle $A_e+B_f\le T$, the event $N_f$ that $f$ remains unfinished has the same probability as the upper left corner, and the event $N_e$ that $e$ remains unfinished has the same probability as the lower right corner. The events need not coincide with the corners.}\label{fig:corners}
\end{figure}

\smallskip\emph{Blocking steps.} The intervals $I_g$, $g\in E$, are disjoint. For each $e$ those with $g<e$ have total length $Z_e<\infty$ and lie in $(0,Z_e)$, so they cover it up to a null set. If there is a last step of rate $0$, its interval covers the rest. Otherwise the $A_e$ are unbounded by \eqref{eq:ass}, since the sum of the durations of a finite set of steps is at most the completion time of its last element. Hence almost surely the intervals cover $(0,\infty)$ up to a null set, and by Fubini's theorem, for almost every $s$,
\begin{equation}\label{eq:cover}
   \sum_{g>e}a_g(s)=\PP(A_e\le s).
\end{equation}
Let $f\in F$ have a positive rate. On $\{B_f<T\}$ the point $T-B_f$ is independent of the durations in $E$ and has a density, so almost surely it lies in exactly one interval $I_g$. We call this $g$ the \emph{blocking step} for $f$. Its position in the order determines whether $f$ is completed. Indeed, the steps of $E$ before $f$ form an initial segment of $E$. If $g\pre f$, then their durations add up to at least $A_g>T-B_f$, and $f$ is not completed in the pooled process. If $f\pre g$, then they add up to at most $Z_g<T-B_f$, and $f$ is completed.

\smallskip\emph{The probability of $N_f$.} Let $e\in E$ and $f\in F$ have positive rates. Let $N_{f}$ be the event that $B_f<T$, that the blocking step $g$ for $f$ satisfies $g>e$, and that $f$ is not completed. Since $\pre$ is independent of the durations and $B_f$ has the density $v_f=r_fb_f$,
\begin{align}
  \PP(N_f)&=\sum_{g>e}\theta_{gf}\int_0^T a_g(s)\,v_f(T-s)\,ds
   =\sum_{g>e}\int_0^x a_g(s)\,v_f(T-s)\,ds\notag\\
   &=\int_0^x\PP(A_e\le s)\,v_f(T-s)\,ds=\PP(A_e+B_f\le T,\;B_f\ge y).\label{eq:corner}
\end{align}
Here the second equality follows from the definition of $\theta_{gf}$ and the third from \eqref{eq:cover}. Without the condition $g>e$ the same computation gives $\PP(B_f<T,\ f\text{ not completed})=\PP(y\le B_f\le T)$, hence $\PP(f\in C_\pre(T))=\PP(B_f\le y)$. By symmetry, with $1-\theta_{eh}$ in the role of $\theta_{gf}$, the corresponding event $N_e$ for $e$ and blocking steps $h>f$ has probability $\PP(A_e+B_f\le T,\,A_e\ge x)$, and $\PP(e\in C_\pre(T))=\PP(A_e\le x)$.

\smallskip\emph{Joint completion.} If $e$ and $f$ are both completed, then $A_e+B_f\le T$, because the later of the two has the other among its predecessors. On $\{A_e+B_f<T\}$ the blocking step for $f$ comes after $e$, since $A_e<T-B_f$. Conversely, if the blocking step $g$ satisfies $g>e$, then $A_e\le Z_g<T-B_f$. Hence, on $\{A_e+B_f<T\}$, the step $f$ is not completed exactly on $N_f$, and $e$ is not completed exactly on $N_e$. The two events are disjoint, since $e<g\pre f$ on $N_f$ and, in the same way, $f\pre e$ on $N_e$. The completion times have densities, so the boundaries of the regions have probability zero. Therefore
\begin{align*}
 \PP(e,f\in C_\pre(T))&=\PP(A_e+B_f\le T)-\PP(A_e+B_f\le T,B_f\ge y)-\PP(A_e+B_f\le T,A_e\ge x)\\
  &=\PP(A_e\le x)\,\PP(B_f\le y).
\end{align*}

\smallskip\emph{Equality in law.} In both experiments the completed steps of each clock form an initial segment, and a step of rate $0$ is never completed. The event that a given finite set of steps is completed therefore depends only on the last step from $E$ and the last step from $F$ in this set, or on one of them if the other clock does not occur. Its probability is the same in both experiments. These events are closed under finite intersections and generate the $\sigma$-field, which proves the equality of the laws. The case $T=0$ is trivial.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pool} for more clocks] We add the clocks one by one and first check that the pooled process of two clocks contains a clock that satisfies \eqref{eq:ass}. Fix $\pre$. A sum of independent exponential variables is almost surely finite or almost surely infinite, by the zero-one law. Which of the two holds depends on the order and the rates only, not on the durations. Suppose that the predecessors of some $f\in F$ have infinite total duration. Those from $F$ have a finite sum by \eqref{eq:ass}, so those from $E$, which form an initial segment of $E$, have an infinite one. This segment contains every $e\in E$, since otherwise its sum would be at most $Z_e<\infty$. For every $e\in E$ the predecessors from $F$ then precede $f$ and have a finite sum. Thus the steps with finite predecessor sums form an initial segment of $(E\sqcup F,\pre)$ that contains all of $E$ or all of $F$ and satisfies \eqref{eq:ass}. The remaining steps can never be completed. We can therefore condition on $\pre$, pool the initial segment with the next clock, put the remaining steps at the end, and proceed by induction on the number of clocks. The comparisons \eqref{eq:theta} depend measurably on the uniform variables drawn before: whether a step belongs to the initial segment and all functions \eqref{eq:occ} are obtained by countably many limits from finite sums, whose laws are measurable functions of finitely many comparisons.
\end{proof}

\begin{remark} For finite lists the theorem can also be expressed as an identity between occupation probabilities. We number the steps of both lists from $0$, write $a_i$, $b_j$ for the functions \eqref{eq:occ}, and put $\theta_{i,-1}=0$, $\theta_{-1,j}=1$. Then for $x,y>0$
\[
  a_i(x)b_j(y)=(\theta_{ij}-\theta_{i,j-1})\,c_{ij}+(\theta_{i-1,j}-\theta_{ij})\,d_{ij},
\]
where $c_{ij}$ is the probability that a single clock whose order begins with the first $i$ and $j$ steps of the two lists, followed by the next step of the first list, is in that step at time $T$, and $d_{ij}$ is defined in the same way with the next step of the second list. Since occupation probabilities of finite lists are, up to constant factors, divided differences of exponential functions, this is an identity for such divided differences.
\end{remark}

\section{Remaining durations and Brownian maxima}\label{sec:rest}

\subsection*{Remaining durations} At time $t$ a step $e$ has the remaining duration $V_e=(W_e-(t-Z_e)_+)_+$. This is $W_e$ if $e$ has not begun, and $\infty$ if $r_e=0$.

\begin{theorem}\label{thm:rest}
In Theorem~\ref{thm:pool} the completed steps together with all remaining durations have the same joint law in both experiments. Given the set of completed steps, the remaining durations of the others are independent and exponential with their original rates.
\end{theorem}
\begin{proof}
For a single list the statement on the conditional law is the Markov property of a pure birth process. We first prove it in general, for a fixed order in which predecessor sums may be infinite. Let $J$ be a nonempty finite set of steps with positive rates and $z_e\ge0$ for $e\in J$. On the event that no step of $J$ is completed, we consider the map that replaces $W_e$ by $W_e+z_e$ for $e\in J$. The first step of $J$ remains unfinished, no later step of $J$ has begun either before or after the replacement, and earlier steps are not affected. Hence the completed set does not change, and every $V_e$, $e\in J$, increases by exactly $z_e$. This map is a bijection onto the event that $V_e>z_e$ for all $e\in J$, up to a null set. Its inverse subtracts $z_e$ from $W_e$: the time already spent in the first step of $J$ depends only on the steps before it, so this step remains unfinished and no later step of $J$ begins. Given all other durations, the joint density of $(W_e)_{e\in J}$ changes by the factor $\exp(-\sum_{e\in J}r_ez_e)$. So for any event determined by the completed set, its joint probability with $\{V_e>z_e\text{ for all }e\in J\}$ is this factor times its joint probability with $\{V_e>0\text{ for all }e\in J\}$. This gives the conditional law for a fixed order. Since it is the same for all orders and the random order is independent of the durations, it also holds for the pooled process. The equality of the joint laws now follows from Theorem~\ref{thm:pool}.
\end{proof}
After the observation the clocks can therefore be separated and continued independently, with the joint law of the separate processes.

\subsection*{Running maxima of Brownian motions}
We now describe the running maximum of a Brownian motion by a clock with densely ordered steps. Let $\nu(dr)=\frac{\sqrt2}{\pi}r^{-1/2}dr$ on $(0,\infty)$. As steps we take the points $(a,r)$ of a Poisson point process on $(0,\infty)^2$ with intensity $da\,\nu(dr)$, where $r$ is the rate of the step and the steps are ordered by their \emph{level} $a>0$. Then there are infinitely many steps between any two given ones, and there is no first step. Given the points, let the durations be independent exponential variables with these rates. Under the joint law of the points and the durations, the total duration $D(a)$ of all steps up to level $a$ is a subordinator, that is, a right-continuous increasing process with stationary independent increments, and for $z>0$
\[
   -\log\EE e^{-zD(a)}=a\int_0^\infty\frac{z}{z+r}\,\nu(dr)=a\sqrt{2z}.
\]
Hence $D$ has the law of the first passage times $a\mapsto\inf\{t:\beta_t>a\}$ of a standard Brownian motion $\beta$, and the level reached by time $t$, $\inf\{a:D(a)>t\}$, has the law of its running maximum, jointly for all $t$. Since almost surely $D(a)<\infty$ for all $a$ and $D(a)\to\infty$ as $a\to\infty$, condition \eqref{eq:ass} holds for almost all point configurations.

\begin{corollary}
Let $M_1,\dots,M_d$ be the running maxima of independent standard Brownian motions and $t_1,\dots,t_d\ge0$. Generate independent Poisson point configurations as above, one for each motion. There is a random order of all points, independent of the durations given the points, with the following property. If the pooled clock is observed at time $t_1+\dots+t_d$ and the separate clocks are continued from there as in Theorem~\ref{thm:rest}, the levels reached have the joint law of the processes $M_l(t_l+s)$, $s\ge0$, $l=1,\dots,d$.
\end{corollary}
\begin{proof}
We apply Theorems~\ref{thm:pool} and~\ref{thm:rest} conditionally on the points. The order can be chosen as a measurable function of the points and the uniform variables, because it is determined by countably many comparisons with probabilities that depend measurably on the rates. On a separate clock the remaining durations up to level $a$ add up to $(D(a)-t_l)_+$, and the infimum of the levels at which this exceeds $s$ is $\inf\{a:D(a)>t_l+s\}$. As a process in $s$ this has the law of $M_l(t_l+s)$.
\end{proof}
The order in the corollary depends on the points, and in general an order that is independent of them does not have the stated property. To see this, let $d=2$ and $t_1=t_2=1$, and suppose that the clock follows an increasing path in the plane of the two levels that is chosen independently of the points and the durations. We parametrize the path by the sum of the two levels. By the independence and stationarity of the increments, the sum of the two levels reached at time $2$ has the law of the maximum of one Brownian motion at time $2$, whose mean is $2/\sqrt\pi\approx1.128$. The sum $M_1(1)+M_2(1)$, on the other hand, has mean $2\sqrt{2/\pi}\approx1.596$.

\section{Characterization by a probe}\label{sec:back}

\begin{proof}[Proof of Theorem~\ref{thm:back}]
We first show that the condition is sufficient. Let $T=x+y$ and fix an order of the steps. A pair of counts that does not arise from a prefix of the order has probability zero in the pooled process. For every other pair the probability is the difference between the probability that the corresponding prefix is completed by time $T$ and the probability that the prefix extended by the next step is completed by time $T$. Each of these two probabilities involves one arrival time of the process and at most one independent waiting time of the probe. Hence only the marginal laws of the $S_n$ matter, and we may assume that the waiting times are independent. If some rate vanishes, we end the list with the first step of rate $0$, since all later times are infinite. Otherwise $\PP(S_n\le t)\to0$ as $n\to\infty$, so the list does not explode. In both cases Theorem~\ref{thm:pool} applies. In an order of two lists a step with infinitely many predecessors comes after all steps of an infinite list, and therefore it is almost surely never completed. Hence the order can be replaced by the sequence of the labels of all steps with finitely many predecessors, which we extend arbitrarily if it is finite. If the waiting times are independent, dividing the Laplace transforms of $S_{n+1}$ and $S_n$ gives the last statement of the theorem.

To prove that the condition is necessary, we put
\[
  a_i(t)=\PP(S_i\le t<S_{i+1}),\qquad D_i(t)=D_i(t;\mu)=\EE\big[e^{-\mu(t-S_i)}\one_{\{S_i\le t\}}\big],
\]
where $e^{-\mu(t-S_i)}\one_{\{S_i\le t\}}$ is understood to be $0$ if $S_i=\infty$. Fix $\mu$, $x$ and $y$, and let $R_i$ be the probability that the first $i$ steps in the order all come from the process, so that $R_0=1$. At time $T=x+y$ we consider the event that in the pooled process exactly $i$ steps of the process and not the step of the probe have been completed. Distinguishing whether the step after the first $i$ steps comes from the probe or from the process, we obtain
\begin{equation}\label{eq:one}
  a_i(x)e^{-\mu(T-x)}=(R_i-R_{i+1})D_i(T)+R_{i+1}a_i(T).
\end{equation}
We determine the rates by induction. Suppose that $S_0,\dots,S_i$ have the required laws with positive rates $\lambda_0,\dots,\lambda_{i-1}$. (Once a rate $0$ occurs, all later times are infinite and nothing is left to prove.) For $j<i$ the difference $e^{-\mu t}-e^{-\lambda_jt}=(\lambda_j-\mu)\int_0^te^{-\lambda_ju}e^{-\mu(t-u)}du$, convolved with the law of $S_j$, gives
\begin{equation}\label{eq:dj}
  D_j-a_j=(1-\mu/\lambda_j)\,D_{j+1}.
\end{equation}
Let $\mu$ be different from all $\lambda_j$, $j<i$. From \eqref{eq:one}, \eqref{eq:dj} and $D_0(t)=e^{-\mu t}$ we obtain successively for $j=0,\dots,i$
\[
   R_jD_j(T)=D_j(x)e^{-\mu(T-x)}.
\]
With $j=i$ in \eqref{eq:one},
\begin{equation}\label{eq:key}
  \big[a_i(x)-D_i(x;\mu)\big]e^{-\mu(T-x)}=R_{i+1}\big[a_i(T)-D_i(T;\mu)\big],\qquad 0\le R_{i+1}\le1 .
\end{equation}
Hence the left side lies between $0$ and the bracketed expression on the right. This condition no longer involves the unknown probability $R_{i+1}$. Since it is closed, it extends by continuity in $\mu$ to every $\mu\ge0$.

Fix $T>0$. As $\mu$ increases from $0$ to $\infty$, $D_i(T;\mu)$ decreases strictly and continuously from $\PP(S_i\le T)$ to $0$, while $0\le a_i(T)\le\PP(S_i\le T)$. We claim that $a_i(T)>0$. Suppose that $a_i(T)=0$. Then the condition just derived gives $a_i(x)\le D_i(x;\mu)$ for all $\mu\ge0$, and letting $\mu\to\infty$ we obtain $a_i(x)=0$ for $0<x\le T$. This is impossible, since $\int_0^Ta_i(x)\,dx$ is the expected time that the process spends in state $i$ before $T$, and this is positive because $\PP(S_i<T)>0$ and $S_i<S_{i+1}$ if $S_i<\infty$. So there is exactly one $\mu\ge0$ with $D_i(T;\mu)=a_i(T)$. For this $\mu$ the condition forces
\[
   a_i(x)=D_i(x;\mu)\qquad\text{for all }0\le x\le T .
\]
In particular, the $\mu$ found for $T$ also solves the equation for every smaller horizon. By uniqueness it does not depend on $T$, and we denote it by $\lambda_i$. Then $\PP(S_{i+1}\le t)=\PP(S_i\le t)-a_i(t)$ is the distribution function of $S_i$ plus an independent exponential waiting time of rate $\lambda_i$.
\end{proof}

\begin{remark}
For the first waiting time one suitably chosen probe suffices. Suppose that $0<\PP(S_1>T)<1$ for some $T$, and that the process can be pooled at all $x,y\ge0$ with the probe whose rate $\mu$ is given by $e^{-\mu T}=\PP(S_1>T)$. Then $S_1$ is exponential with rate $\mu$. To see this, note that for $i=0$ the bracketed expression on the right of \eqref{eq:key} vanishes, so $\PP(S_1>x)=e^{-\mu x}$ for $0\le x\le T$. For $t>T$ we consider the observation times $T$ and $t-T$, for which the left side of \eqref{eq:key} vanishes. The event that the process has completed a step while the probe has not has the positive probability $(1-e^{-\mu T})e^{-\mu(t-T)}$. Hence $R_1>0$, and $\PP(S_1>t)=e^{-\mu t}$ follows.
\end{remark}

\section{Pooling at two observation times}\label{sec:two}

\begin{proof}[Proof of Theorem~\ref{thm:two}]
If all rates are equal to $\lambda>0$, let every step be taken from list $l$ with probability $p_l$, independently of the others. This is the usual marking of a Poisson process: the marked counts are independent Poisson processes with rates $p_l\lambda$.

Conversely, let $\lambda_{l,j}$ be the rate of list $l$ after $j$ completed steps, and let $\Lambda$ be the rate of the first step in the pooled order. We compare the probabilities that no step has been completed and obtain $\EE e^{-\Lambda t}=e^{-mt}$ with $m=\sum_lp_l\lambda_{l,0}$ for $t=t_1$ and for $t=t_2$. Thus equality holds in Jensen's inequality for the power $t_2/t_1$ of the variable $e^{-\Lambda t_1}$, and this is possible only if $\Lambda=m$ almost surely. In the separate observations every list has a positive probability of being the only one with a completed step. The same is true in the pooled process, and in this case the first step in the pooled order comes from this list. Hence every list supplies the first step with positive probability, and all initial rates are equal to $\lambda:=m$.

Suppose now that not all rates are equal to $\lambda$, and let $j\ge1$ be the smallest index with $\lambda_{l,j}\ne\lambda$ for some $l$. For a count vector $n$ with $|n|=j$ let $q_n$ be the probability that the first $j$ steps in the pooled order have these counts, and let $w_n=j!\prod_l(p_l^{n_l}/n_l!)$ be the corresponding multinomial probability. Since $\sum_nq_n=\sum_nw_n=1$, we obtain a contradiction if we show that $q_n\ge w_n$ for all $n$ with strict inequality for at least one of them.

Put $\pi(t)=e^{-\lambda t}(\lambda t)^j/j!$. If $n$ has at least two positive coordinates, then no list has completed $j$ steps, and all current rates are still $\lambda$. Therefore the state $n$ has probability $q_n\pi(t)$ in the pooled process and $w_n\pi(t)$ in the separate observation, and $q_n=w_n$.

It remains to consider the vectors $n$ with a single positive coordinate $n_l=j$. We write $p=p_l$, $q=q_n$, $\delta=\lambda_{l,j}-\lambda$, and let $q^+$ be the probability that the first $j+1$ steps all come from list $l$. We condition on the time $s$ of the $j$-th step and substitute $u=(t-s)/t$ in the pooled process and $u=(pt-s)/(pt)$ in the separate observation, where list $l$ is observed at time $pt$. Dividing by $\pi(t)$, we obtain
\begin{equation}\label{eq:pure}
  q+q^+A(t)=p^j\big(1+A(pt)\big),\qquad A(t)=\int_0^1j(1-u)^{j-1}\big(e^{-\delta tu}-1\big)du ,
\end{equation}
for $t=t_1,t_2$. If $\delta=0$, then $q=p^j=w_n$. Suppose now that $\delta\ne0$. Integration by parts gives $A(t)=-\delta t\int_0^1(1-u)^je^{-\delta tu}du\ne0$ and
\[
   Q(t):=\frac{A(pt)}{A(t)}=\EE_t\left[\frac{(1-V/p)_+^j}{(1-V)^j}\right],
\]
where $V$ has a density proportional to $(1-v)^je^{-\delta tv}$ on $(0,1)$. The function of $V$ is nonincreasing and not constant, so its covariance with $V$ is negative and $Q'(t)=-\delta\Cov(\cdot,V)$ has the sign of $\delta$. Since $A'$ has the opposite sign, $(1/A)'$ has the sign of $\delta$ as well. Subtract $p^j$ in \eqref{eq:pure}, divide by $A(t)$, and take the difference between $t_2$ and $t_1$:
\[
   (q-p^j)\Big(\frac1{A(t_2)}-\frac1{A(t_1)}\Big)=p^j\big(Q(t_2)-Q(t_1)\big).
\]
Here the second factor on the left and the right side both have the sign of $\delta$, and hence $q>p^j=w_n$. By the choice of $j$ we have $\delta\ne0$ for at least one list, so the inequality is strict for at least one $n$, which completes the proof.
\end{proof}

\section{Proofs on reliability}\label{sec:rel}

\begin{proof}[Proof of Theorem~\ref{thm:rel}]
If some $p_i=0$, then almost surely $s_i=0$ and $L=0$. Otherwise we represent $s_i$ by the number of survivors at time $t_i=-w_i\log p_i$ among $n_i$ independent exponential lifetimes with mean $w_i$. This number has the required binomial law, since each lifetime exceeds $t_i$ with probability $p_i$. By the memoryless property the waiting times between successive failures, followed by an infinite one, form a list with rates $n_i/w_i,(n_i-1)/w_i,\dots,1/w_i,0$, whose completed steps are the $n_i-s_i$ observed failures. The observation times add up to $T=-\log P$. By Theorem~\ref{thm:pool} the numbers of failures of the $k$ types have the joint law of the numbers of steps from the $k$ lists that a single pooled list has completed by time $T$.

We condition on the order, and for $0\le l\le\sum_in_i$ we let $K_l$ be the probability that the first $l+1$ steps, with an independent copy of the durations, take longer than $T$. Equivalently, $K_l$ is the probability that at most $l$ steps are completed by time $T$. The numbers $l$ with $K_l\le\alpha$ form an initial segment, and therefore the probability that the number of completed steps belongs to this segment is at most $\alpha$. Now suppose that $l$ steps have been completed. Then the rates of the first $l$ steps are those of the observed failures, in some order, and the rate of the next step is one of the $s_i/w_i$ and hence at least their minimum. Replacing it by the minimum can only make the waiting time stochastically longer. It follows that $\PP(Z>T\mid\text{data})\ge K_l$, so for every fixed order the event $\PP(Z>T\mid\text{data})\le\alpha$ has probability at most $\alpha$. This event contains $\{L>P\}$ and is determined by the data alone. Averaging over the order, we obtain the theorem.
\end{proof}

We now turn to Theorem~\ref{thm:lm} and reduce it to a comparison of tails for a single type. For real numbers $0<b\le n$ let $C(b,n)$ be minus the logarithm of a variable with law $\Beta(b,n-b+1)$. If $b$ and $n$ are integers, this is a sum of independent exponential variables with rates $b,b+1,\dots,n$.

\begin{lemma}\label{lem:comp}
Let $n\ge y\ge1$ be integers, $0<b\le y$, and let $E_1,E_2,\dots$ be independent standard exponential variables, independent of $C(y,n)$. If $0\le l_j\le 1/y$ and $\sum_jl_j\le\log(y/b)$ for finitely many $l_j$, then
\[
   \PP\Big(C(y,n)+\sum_jl_jE_j\ge z\Big)\le\PP\big(C(b,n)\ge z\big)
\]
for every $z$ at which the right side is at most $\frac15$.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:lm} from Lemma~\ref{lem:comp}]
We may assume $R>0$. Choose a type $a$ such that $s_a/w_a$ is smallest and put $y=s_a$, $n=n_a$ and $b=nR^{1/w_a}$. Then $0<b\le y$, since $R\le(s_a/n_a)^{w_a}$. After division by $w_a$, the terms of type $a$ in $Z$ and the term with $E_0$ are exponential variables with rates $y,y+1,\dots,n$. So $Z/w_a$ has the law of $C(y,n)+\sum_{i\ne a}\sum_{j=s_i+1}^{n_i}l_{ij}E_{ij}$ with
\[
   l_{ij}=\frac{w_i}{w_a\,j}<\frac1y,\qquad
   \sum_{i\ne a}\sum_{j=s_i+1}^{n_i}l_{ij}\le\sum_{i\ne a}\frac{w_i}{w_a}\log\frac{n_i}{s_i}=\log\frac yb .
\]
The first inequality follows from the choice of $a$. For the second one we sum the inequality $1/j\le\log(j/(j-1))$, which holds for $j\ge2$. The value $j=1$ does not occur, because $R>0$ implies $s_i\ge1$ for all $i$. By Lemma~\ref{lem:comp} the $(1-\alpha)$-quantile of $Z/w_a$ is at most that of $C(b,n)$. Hence the term with index $a$ in \eqref{eq:soms} is at most $L$, and so is the minimum.
\end{proof}

\subsection*{A tail inequality} The proof of Lemma~\ref{lem:comp} uses a computer-assisted inequality. We write $\Gamma(0,s)=\int_s^\infty e^{-u}\,du/u$ for the exponential integral and describe a nonnegative variable $X$ by a nonnegative function $\kappa$ on $(0,\infty)$ with
\begin{equation}\label{eq:kern}
   \EE e^{-zX}=\exp\Big(-\int_0^\infty(1-e^{-zs})\,\kappa(s)\,\frac{ds}s\Big).
\end{equation}
An exponential variable with mean $l$ has $\kappa(s)=e^{-s/l}$, and $\kappa$ is additive for independent sums. By Malmst\'en's formula for the gamma function, $C(v,n)$ has
\[
  \kappa(s)=\frac{e^{-vs}-e^{-(n+1)s}}{1-e^{-s}} .
\]

\begin{lemma}\label{lem:key}
Let $\rho>0$, let $X$ satisfy \eqref{eq:kern}, and suppose that $e^{\rho s}\kappa(s)$ is nonincreasing and at least $1$. Let $g$ be the density of $X$. If $\PP(X>x)\le\frac15$, then for all $r\ge\rho$
\[
   \int_0^xg(x-s)\,\Gamma(0,rs)\,ds\le\int_0^xg(x-s)\,e^{-rs}\,ds .
\]
Consequently $r\int_0^xg(x-s)\Gamma(0,rs)\,ds$ is nonincreasing in $r\ge\rho$.
\end{lemma}
The monotonicity follows from the inequality because $\frac{d}{dr}\,r\Gamma(0,rs)=\Gamma(0,rs)-e^{-rs}$. We deduce the inequality from its analogue for laws on a fine lattice. Let $1-10^{-14}\le q<1$, and let the probabilities $g_0,g_1,\dots$ satisfy $(j+1)g_{j+1}=\sum_{i\le j}\kappa_ig_{j-i}$ for all $j\ge0$, with a summable sequence such that $\kappa_i\ge q^{i+1}$ and $\kappa_{i+1}\le q\,\kappa_i$. If $\sum_{i>m}g_i\le\frac15$ and $0<p\le q$, then
\[
   \sum_{i\le m}g_{m-i}\sum_{j\ge i}\frac{p^{j+1}}{j+1}\le\sum_{i\le m}g_{m-i}\,p^{i+1}.
\]
This is proved by contradiction in Appendix~\ref{app:lattice}. If the inequality fails, then two convolutions of $g$ increase up to $m$. The first one gives $\delta=(m-\mu)(1-q)/q\le2$, where $\mu$ is the mean of $g$. The second one yields linear inequalities for sums over a compound Poisson factor of $g$, and in each of $14$ ranges of $\delta$ a linear combination of these inequalities contradicts $\sum_{i>m}g_i\le\frac15$. We found the coefficients of these combinations numerically. The required signs are then verified by checking two inequalities between rational numbers on each of $989$ intervals, and in the Lean proof this is done by the kernel.

\begin{proof}[Proof of Lemma~\ref{lem:key} from the lattice inequality]
The function $\kappa(s)-e^{-\rho s}$ is nonnegative. By \eqref{eq:kern} the variable $X$ therefore has the law of $Y+E$ with independent summands, where $E$ is exponential with rate $\rho$ and $Y\ge0$ satisfies \eqref{eq:kern} with this function in place of $\kappa$. Since $(1-e^{-zs})/z\le\min(1,s)$ for $z\ge1$, dominated convergence gives $-\frac1z\log\EE e^{-zY}\to0$ as $z\to\infty$, and hence $\PP(Y<\varepsilon)>0$ for every $\varepsilon>0$. So $X$ has a density that is bounded by $\rho$ and positive on $(0,\infty)$, and $\PP(X>x)$ is strictly decreasing in $x\ge0$. For a mesh $h>0$ let $X_h=\sum_{j\ge1}jhN_j$ with independent Poisson variables $N_j$ of means $\kappa(jh)/j$. The functions $\kappa(s)$ and $(1-e^{-zs})/s$ are nonnegative and nonincreasing, and so is their product, the integrand in \eqref{eq:kern}. Therefore its Riemann sums over right endpoints converge to the integral. These sums are the exponents for $X_h$. Hence the Laplace transforms converge, and $X_h\to X$ in law as $h\to0$. The probabilities $g_m=\PP(X_h=mh)$ satisfy the recursion with $\kappa_i=\kappa((i+1)h)$, and the conditions hold with $q=e^{-\rho h}$ if $\rho h\le10^{-14}$. Since $\kappa_i\ge q^{i+1}$, the variable $X_h$ has an independent summand that takes the value $ih$ with probability $(1-q)q^i$, $i\ge0$, so $g_m\le1-q\le\rho h$ for all $m$.

Suppose first that $\PP(X>x)<\frac15$. Then $\PP(X_h>x)<\frac15$ for small $h$. Apply the inequality with $m=\lfloor x/h\rfloor$ and $p=e^{-rh}$. With $s=ih$ its weights are $e^{-r(s+h)}$ on the right. On the left they are Riemann sums of the decreasing function $e^{-ru}/u$ over $[s,\infty)$ with right endpoints, so they lie between $\Gamma(0,r(s+h))$ and $\Gamma(0,rs)$ and equal $\Gamma(0,rs)$ up to a factor that tends to $1$ uniformly for $s\ge\varepsilon$. On $s\ge\varepsilon$ convergence in law gives the limit of both sums, since $X$ has a density. The terms with $s<\varepsilon$ contribute at most $\rho h\sum_{ih<\varepsilon}(C+|\log(r(i+1)h)|)$, which tends to $0$ with $\varepsilon$, uniformly in $h\le\varepsilon$. This proves the inequality. If $\PP(X>x)=\frac15$, then $\PP(X>x')<\frac15$ for $x'>x$, and both sides are continuous in $x$.
\end{proof}

\begin{remark}
Some restriction on the tail is needed in Lemma~\ref{lem:key}: for a single exponential variable with $r=\rho=1$ the inequality says $\gamma+\log x+e^x\Gamma(0,x)\le x$, where $\gamma$ is Euler's constant, and this fails for $x=1.21$, where $\PP(X>x)<0.3$.
\end{remark}

\begin{proof}[Proof of Lemma~\ref{lem:comp} from Lemma~\ref{lem:key}]
We may assume that all $l_j$ are positive. We remove the summands $l_jE_j$ one after the other, and whenever $l_jE_j$ is removed, we replace $y$ by $ye^{-l_j}$. After the first step $y$ need not be an integer, and it may be less than $1$. The argument uses only that $y$ is a real number with $0<y\le n$ and that $l_j\le\min(1,1/y)$ for all $j$. These conditions are preserved when $y$ decreases. For $0\le\tau\le1$ let $Y=ye^{-\tau l_1}$, and let $X_\tau$ be the variable \eqref{eq:kern} with
\[
   \kappa_\tau(s)=\frac{e^{-Ys}-e^{-(n+1)s}}{1-e^{-s}}+(1-\tau)\,e^{-s/l_1}+\sum_{j\ge2}e^{-s/l_j}.
\]
Then $X_0=C(y,n)+\sum_jl_jE_j$ and $X_1=C(ye^{-l_1},n)+\sum_{j\ge2}l_jE_j$ in law. The hypothesis of Lemma~\ref{lem:key} holds with $\rho=Y$, because $n+1-Y\ge1$ and $1/l_j\ge y\ge Y$. Since $Y\le n$, the function $\kappa_\tau(s)-e^{-Ys}$ is nonnegative, so $X_\tau$ has an independent exponential summand of rate $Y$ and a density $g_\tau\le Y\le y$. Put
\[
   H_\tau(s)=l_1Y\int_s^\infty\frac{e^{-Yu}}{1-e^{-u}}\,du-\Gamma(0,s/l_1).
\]
Near $0$ this grows at most like $|\log s|$, and $\int_0^\infty|H_\tau(s)|\,ds$ is bounded in $\tau$. We claim that for $0\le\tau_0<\tau_1\le1$ and all $x>0$
\begin{equation}\label{eq:tail}
   \PP(X_{\tau_1}>x)-\PP(X_{\tau_0}>x)=\int_{\tau_0}^{\tau_1}\int_0^xg_\tau(x-s)H_\tau(s)\,ds\,d\tau .
\end{equation}
Both sides are bounded and continuous in $x$, since the densities $g_\tau$ are bounded by $y$. By \eqref{eq:kern} and $\frac{1-e^{-zs}}z=\int_0^se^{-zu}\,du$ the derivative of $\int_0^\infty e^{-zx}\,\PP(X_\tau>x)\,dx=(1-\EE e^{-zX_\tau})/z$ in $\tau$ is $\EE e^{-zX_\tau}\int_0^\infty e^{-zs}H_\tau(s)\,ds$. Here we may differentiate under the integral sign, because $|\partial_\tau \kappa_\tau(s)|\le l_1y\,se^{-ys/e}/(1-e^{-s})+e^{-s/l_1}$ for all $\tau$, by $l_1\le1$. By Fubini's theorem both sides of \eqref{eq:tail} have the same Laplace transform, so they agree.

Since $1-e^{-u}\le u$, the first term of $H_\tau(s)$ is at least $l_1Y\,\Gamma(0,Ys)$. If $\PP(X_\tau>x)\le\frac15$, the monotonicity in Lemma~\ref{lem:key}, applied to $r=1/l_1$ and $r=Y$, shows that the inner integral in \eqref{eq:tail} is nonnegative. Hence $\PP(X_\tau>x)$, which is continuous in $\tau$, is nondecreasing in $\tau$ on any interval on which it is at most $\frac15$. Let $\PP(X_1>x)<\frac15$, and let $\tau^*$ be the smallest number such that $\PP(X_\tau>x)<\frac15$ for $\tau^*<\tau\le1$. On this interval the probability is nondecreasing in $\tau$, so at $\tau^*$ it is at most $\PP(X_1>x)<\frac15$. By continuity $\tau^*=0$, and hence $\PP(X_0>x)\le\PP(X_1>x)$. If $\PP(X_1>x)=\frac15$, this holds for all larger $x$, and so for $x$ by continuity.

After all $l_j$ have been removed, $C(y,n)+\sum_jl_jE_j$ has been compared with $C(y',n)$, where $y'=y\exp(-\sum_jl_j)\ge b$. Finally $C(y',n)$ is stochastically smaller than $C(b,n)$, because the ratio of the two densities is a constant times $e^{-(y'-b)x}(1-e^{-x})^{-(y'-b)}$, which is nonincreasing in $x$. We apply these comparisons in reverse order, starting from the bound $\PP(C(b,n)>z)\le\frac15$, so that the required tail bound holds at each step.
\end{proof}

\begin{lemma}\label{lem:small}
Let $0<u<1$ and $0<\alpha\le\frac12$. Then $\Beta^{-1}_\alpha(nu,n(1-u)+1)$ is nondecreasing in the real number $n>0$.
\end{lemma}
\begin{proof}
The variable $C(nu,n)$ has a density $f_n$ proportional to $e^{-nux}(1-e^{-x})^{n(1-u)}$, so $(\log f_n)'=n\psi$ on $(0,\infty)$ with
\[
   \psi(x)=\frac{1-u}{e^x-1}-u .
\]
The function $\psi$ is convex and decreasing and vanishes at $x_0=-\log u$. Let $m=a^2n$ with $a>1$, and let $Y=x_0+a(C(mu,m)-x_0)$. For $x>0$ the logarithmic derivative of the density of $Y$ at $x$ is $\frac ma\,\psi(x_0+\frac{x-x_0}a)\le\frac m{a^2}\psi(x)=n\psi(x)$ by convexity, and $f_n(x)=0$ for $x\le0$. So the ratio of $f_n$ to the density of $Y$ is nondecreasing, and $C(nu,n)$ is stochastically larger than $Y$. Convexity also gives $\psi(x_0+s)+\psi(x_0-s)\ge0$, hence $f_m(x_0+s)\ge f_m(x_0-s)$ for $0<s<x_0$, and the $(1-\alpha)$-quantile $z$ of $C(mu,m)$ is at least $x_0$. The $(1-\alpha)$-quantile of $C(nu,n)$ is therefore at least $x_0+a(z-x_0)\ge z$.
\end{proof}

\begin{example}
The condition on $\alpha$ in Theorem~\ref{thm:lm} cannot be omitted. Let $k=2$, $w_1=w_2=1$, $n_1=10^5$, $n_2=10^{30}$, $\alpha=0.479$ and
\[
  p_1=0.9999926394803774,\qquad p_2=0.99999999000001 .
\]
Put $c=0.99999999$. If all tests of type $1$ are successful and $s_2/n_2\ge c$, then $R\ge c$ and $B>P$, and this event has probability at least $0.4790000049$. For $R=c$ the difference $B-P$ lies between $3.2\cdot10^{-13}$ and $3.3\cdot10^{-13}$. When $R$ increases, both beta laws are shifted to the right by the monotone likelihood ratio property, so $B>P$ for all $R\ge c$. The script \texttt{verify/check\_examples.py} proves the bounds at $R=c$ and the bound on the probability with rational numbers. The numbers were found with the help of an iterated limit, which also explains why such examples exist. Suppose that all tests of type $1$ are successful, which has probability $p_1^{n_1}$. First let $n_2\to\infty$, so that $R$ tends to $p_2$ in probability. Then let $n_1\to\infty$ with fixed values of $t=-n_1\log p_1$ and $\nu=n_1(1-p_2)$. The probability that a variable with the law $\Beta(n_1R,\,n_1(1-R)+1)$ is less than $P$ then tends to the probability that a gamma variable with shape $1+\nu$ and scale $1$ exceeds $t+\nu$. As $\nu\to0$, this is $e^{-t}\big(1+\nu(\gamma+\log t+e^t\Gamma(0,t)-1)+o(\nu)\big)$. The coefficient of $\nu$ inside the parentheses increases in $t$ and is negative for $t<0.7361$, in particular for $e^{-t}=0.479$. For small $\nu$ the limit is then less than $e^{-t}$. For $\alpha$ between these two numbers we obtain $B>P$ with a probability close to $e^{-t}$, if $n_1$ is large and $n_2$ is sufficiently large depending on $n_1$.
\end{example}

\section*{Code and formal proofs} The repository \url{https://github.com/zero-sorry/one-clock} contains the Lean proofs, the scripts for the numerical examples and the script for the finite check in Appendix~\ref{app:lattice}. Appendix~\ref{sec:lean} states which results are proved in Lean. No external data were used.

\section*{Use of AI tools} The research questions, framing, verification standards, scope decisions and editorial review for this work were directed by the human author, who takes responsibility for the final manuscript and release. Large language model assistants contributed to exploratory search, drafting mathematical arguments and text, mechanizing proofs in Lean~4 and writing the verification scripts.

\appendix

\section{The lattice inequality}\label{app:lattice}
We prove the lattice inequality used in Lemma~\ref{lem:key}. The argument has four stages: the log-concavity of $g$, two convolution estimates, tail bounds, and a finite verification with rational numbers. The script \texttt{verify/check\_lattice.py} reproduces all finite checks in exact rational arithmetic.

Let $g$ be a probability law on $\{0,1,\dots\}$ with $(j+1)g_{j+1}=\sum_{i\le j}\kappa_i g_{j-i}$, where $\kappa$ is summable, $\kappa_i\ge q^{i+1}$, $\kappa_{i+1}\le q\kappa_i$ and $1-10^{-14}\le q<1$. Put $T_i=\sum_{j\ge i}g_j$. If $m\ge0$ is an integer and $S=T_{m+1}\le1/5$, then
\begin{equation}\label{eq:latgoal}
 (g*L_p)_m\le(g*Q_p)_m,\qquad Q_{p,i}=p^{i+1},\quad
 L_{p,i}=\sum_{j\ge i}\frac{p^{j+1}}{j+1},\qquad 0<p\le q .
\end{equation}
Suppose, for contradiction, that the left side is larger. We show that two convolutions of $g$ then increase up to $m$, and we deduce from this that $S>1/5$. The first convolution bounds the difference between $m$ and the mean of $g$ from above, and the second one yields the linear estimates \eqref{eq:latlinear}. Write $Q=Q_q$ and $\Delta u_i=u_i-u_{i-1}$, with sequences extended by zero to negative indices.

\smallskip\emph{Log-concavity of $g$.} The recursion gives the logarithmic derivative $\sum_i\kappa_i z^i$ of the generating function, which is therefore $\exp\{\sum_i\kappa_i(z^{i+1}-1)/(i+1)\}$. Hence $\mu=\sum_i\kappa_i$ is the mean. Splitting $\kappa=Q+(\kappa-Q)$ gives $g=b*f$, where $b_i=(1-q)q^i$ and $f$ is compound Poisson with jumps $i+1$ of intensity $(\kappa_i-Q_i)/(i+1)$. Thus $g_i>0$ and $g_i-qg_{i-1}=(1-q)f_i$, so $r_j=g_{j+1}/g_j\ge q$. Subtracting $q$ times the preceding recursion and dividing by $g_j$ we obtain
\begin{equation}\label{eq:latratio}
 (j+1)(r_j-q)=\kappa_0-q-\sum_{i<j}(q\kappa_i-\kappa_{i+1})g_{j-1-i}/g_j .
\end{equation}
If $r_0\ge\cdots\ge r_j$, replacing $j$ by $j+1$ multiplies each quotient by $r_{j-1-i}/r_j\ge1$ and adds a nonnegative term to the sum. Thus $r_{j+1}\le r_j$, proving log-concavity by induction.

\smallskip\emph{Increasing convolutions.} Put $H_{p,i}=(i+1)L_{p,i+1}$. Since $\Delta H_p=L_p-Q_p$, we have $\Delta(g*H_p)_m>0$. The log-concavity of $g$ allows us to transfer this to other kernels, because $\Delta g_{n-i}$ changes sign at most once as $i$ increases, from negative to positive. Therefore, if $U>0$, $\Delta(g*U)_n>0$ and $V/U$ is positive and nondecreasing, then $\Delta(g*V)_n>0$: the new sum is at least the old one times the value of $V_i/U_i$ at the first positive term.

The quotient $H_q/H_p$ is nondecreasing, being a tail average of $(q/p)^{j+1}$ with weights $p^{j+1}/(j+1)$. Thus $\Delta(g*H_q)_m>0$. The same holds at every $n<m$. To see this, we show that $\Delta(g*H_q)_n\le0$ implies $\Delta(g*H_q)_{n+1}\le0$. Since $L_{q,i}/Q_i=\sum_{k\ge0}q^k/(i+k+1)$ decreases in $i$, the terms of $\Delta(g*H_q)_n=\sum_{i\le n}(L_{q,i}-Q_i)g_{n-i}$ change sign at most once, from positive to negative. If this sum is nonpositive, it remains so when each term is multiplied by $r_{n-i}$, which increases in $i$. Moreover, the sum must then contain a negative term, so $L_{q,n+1}<Q_{n+1}$, and the additional term $(L_{q,n+1}-Q_{n+1})g_0$ is negative as well.

Put $d=(1-q)/q\le10^{-12}$ and $x_i=(i+1)d$. We consider kernels $K_i=(i+1)Q_i w(x_i)$ with two choices of a bounded positive weight $w$. The quotient $K/H_q$ is nondecreasing if $C(x)=(x+d)((1+d)w(x)-w(x+d))$ is nondecreasing on the mesh, because $K_i/H_{q,i}$ is the average of $C(x_j)/d$ for $j\ge i$ with weights $q^{j+2}/(j+2)$, by telescoping. In this case $\Delta(g*K)_n>0$ for $n\le m$.

The first choice $w=1$ gives a bound for $m-\mu$. Here $C$ increases, and $K$ is proportional to $b*b$. Since the recursion for $a=g*b*b$ has the coefficients $\kappa+2Q$, we obtain $ma_m=\sum_{i<m}(\kappa_i+2Q_i)a_{m-1-i}\le(\mu+2/d)a_m$. Hence $\delta=d(m-\mu)\le2$.

The second weight is chosen so that the increase of $g*K$ up to $m$ gives the three linear bounds \eqref{eq:latlinear}. Put
\begin{equation}\label{eq:latbasis}
 h(x)=0.00984+\frac{0.2185}{x+0.15}+\frac{0.42065}{x+0.85}+\frac{0.44635}{x+2.8},\quad
 B=x^2h,\ \ F=x(x+d)h,\ \ D=B-B'
\end{equation}
and $w(x)=(F(x)-F(x-d))/(dx)$ for $x\ge d$. A summand $1/(x+a)$ of $h$ contributes $(x+2a-d)/((x+a)(x+a-d))$ to $w$, and the constant $1$ contributes $2$.

To verify that $C$ increases, we clear denominators by multiplying $(C(x+d)-C(x))/d^2$ by $\prod_{a=0.15,0.85,2.8}\prod_{j=-1}^2(x+a+jd)$. In the resulting polynomial we substitute $d=10^{-12}y/(1+y)$ and successively $x=0.45z/(1+z),\, (0.45+1.7z)/(1+z),\,1.7+z$, and we multiply by $(1+y)^{12}$ and, in the first two cases, by $(1+z)^{12}$. In each case all $13^2$ coefficients exceed $0.005$, so the polynomial is positive for $y,z\ge0$. This covers all $x\ge0$ and, since $0<d<10^{-12}$, all values of $d$ that occur. (The Lean proof uses a polynomial identity instead.)

\smallskip\emph{Linear inequalities.} Set $G_i=Q_iF(x_i)$ and $[U]=\sum_{i\le m}f_{m-i}U_i$, where functions are evaluated at $x_i$. Thus $[U]$ is the value of the convolution $f*U$ at $m$. Since $G_i-qG_{i-1}=d^2K_i$, the sequence $A=f*G=d^2(g*K)/(1-q)$ increases up to $m$. We claim
\begin{equation}\label{eq:latlinear}
 [(1+\delta-x)G]\le0,\qquad [Q(1+\delta-x)B]\le3d,\qquad
 [Q D((x-s)_+)]\le27d\quad(s\ge0).
\end{equation}
The recursion for $f$ gives $mA_m=[iG_i]+\sum_{j<m}(\kappa_j-Q_j)A_{m-1-j}\le[iG_i]+(\mu-1/d)A_m$. Multiplying by $d$, we obtain $[(1+\delta-x)G]\le-dA_m$, which implies the first bound. For the second bound we note that $Q_i=e^{-t x_i}$ with $1-d\le t=\log(1+d)/d\le1$, so that $Qx\le2$, $Qx^2\le16$ and, since $B\le0.01x^2+1.09x$, also $QB\le3$. If $1+\delta>0$, then replacing $F$ by $B$ costs at most $d[QB]$, because $x(F-B)=dB$. If $1+\delta\le0$, the second bound is immediate.

For the third bound take $x=x_i$ and $x-d\le y\le x$. Then $D(y)\le D(x)+5d$ and $xw(x)\le B'(x)+3d$ by the mean value theorem, since $0\le B''\le5$ and $0\le(xh)'\le3$. With $B'\le0.02x+1.09$ we obtain $Q_iD(y)\le Q_i(F(x)-(1+d)xw(x))+27d=(G_{i-1}-G_i)/d+27d$. For $k=\lfloor s/d\rfloor$ apply this at $i-k$ with $y=x_i-s$ for $i\ge k$, multiply by $q^k$ and sum against $f_{m-i}$. The differences contribute $-q^k\Delta A_{m-k}/d\le0$, and the terms with $i<k$ vanish since $D(0)=0$.

\smallskip\emph{Tail bounds.} Set $P=g_m/d$ and $c=S/P$. Summing $(1-q)f_j=g_j-qg_{j-1}$ gives $\sum_{j\le n} f_j=1-T_{n+1}+g_n/d$, and thus $[1]=1-S+P\le1$ and $[Q]=P\le S$. Since the ratio $T_i/g_i=1+r_i+r_ir_{i+1}+\cdots$ is nonincreasing, the sequence $\log T_i$ is concave. Hence at every integer it lies on or below the line through its values at $m$ and $m+1$. Therefore
\[
 -1=\int_0^1\log u\,du\le\sum_i g_i\log T_i
 \le\log S+(m+1-\mu)\log(1+g_m/S),
\]
where $g_i=T_i-T_{i+1}$. Since $\log S<-1.6$ and $\log(1+g_m/S)\le g_m/S$, we obtain $0.6c\le\delta+d$. Here $c\ge1$ because $P\le S$, so $0<\delta\le2$ and $c\le4$. Summing the formula for $\sum_{j\le n}f_j$ over $0\le n\le m$ gives
\begin{equation}\label{eq:lattail}
 [x]=1-S+\delta+d+d\sum\nolimits_{i>m}T_{i+1}\le1-S+\delta+d+cS ,
\end{equation}
since $T_{i+1}/g_i\le S/g_m$ for $i>m$.

\smallskip\emph{Combining \eqref{eq:latlinear} and \eqref{eq:lattail}.} We bound $[\ell]$ for a linear function $\ell$ from above by \eqref{eq:latlinear} and from below by \eqref{eq:lattail}. Each row of the table supplies the coefficients for one range $\delta_-<\delta\le\delta_+$. Here $\delta_-$ is the entry $\delta_+$ of the preceding row, and $\delta_-=0$ for the first row. In this range $\delta$ can be replaced by $\delta_-$ in \eqref{eq:latlinear} and by $\delta_+$ in \eqref{eq:lattail}. All entries, including $\delta_+$, are multiplied by $10^6$. They were found numerically, but their origin plays no role in the proof. With $\ell(x)=1+u(1+\delta_+-x)$ we require
\begin{equation}\label{eq:latrow}
 R(x)=4.995+v(1+\delta_--x)B(x)+\sum\nolimits_{j=0}^7 \lambda_jD((x-j/4)_+)-\ell(x)e^x\ge0\quad(0\le x\le8).
\end{equation}
\begin{center}\scriptsize
\setlength{\tabcolsep}{3.4pt}
\begin{tabular}{@{}*{11}{r}@{}}
\toprule
$\delta_+$ & $u$ & $v$ & $\lambda_0$ & $\lambda_1$ & $\lambda_2$ & $\lambda_3$ & $\lambda_4$ & $\lambda_5$ & $\lambda_6$ & $\lambda_7$\\
\midrule
999000 & 372808 & 0 & 5498612 & 0 & 0 & 0 & 105976 & 242157 & 0 & 0\\
1040000 & 500613 & 1562956 & 6320605 & 0 & 0 & 589351 & 510076 & 424107 & 0 & 0\\
1063000 & 591178 & 2946407 & 6748820 & 0 & 385539 & 1295973 & 723205 & 722487 & 0 & 0\\
1082000 & 630359 & 3618766 & 6893891 & 0 & 816681 & 1436540 & 950328 & 839587 & 0 & 0\\
1098000 & 666009 & 4255146 & 6989409 & 0 & 1290569 & 1537389 & 1183170 & 947573 & 0 & 0\\
1114000 & 693209 & 4794930 & 7068734 & 0 & 1736614 & 1613585 & 1398912 & 1047260 & 0 & 0\\
1130000 & 721259 & 5371618 & 7128117 & 0 & 2250336 & 1681237 & 1639603 & 1154057 & 0 & 0\\
1148000 & 784212 & 6701821 & 7134896 & 331002 & 3136703 & 1981787 & 2110698 & 1427062 & 0 & 0\\
1171000 & 774836 & 8216565 & 7634455 & 788438 & 4212077 & 2555340 & 2858864 & 2004216 & 1583729 & 0\\
1205000 & 761380 & 8950124 & 7905952 & 1030239 & 4794915 & 2881877 & 3290831 & 2355813 & 1935721 & 0\\
1263000 & 739473 & 11755315 & 8877352 & 1916747 & 6904698 & 4044237 & 4827986 & 3596983 & 3185118 & 2237254\\
1385000 & 697273 & 14947373 & 9806557 & 3678735 & 8933396 & 5866477 & 6726460 & 5411807 & 4756729 & 4304754\\
1718000 & 603299 & 24837232 & 12063575 & 10590499 & 14867725 & 12383295 & 13107331 & 12047243 & 2783154 & 23182496\\
2000000 & 321304 & 76089514 & 0 & 80828372 & 35445089 & 60703271 & 51041089 & 60626124 & 0 & 153569838\\
\bottomrule
\end{tabular}
\end{center}
The corresponding inequality with $e^{tx}$ and $4.996$ in place of $e^x$ and $4.995$ then holds for all $x\ge0$. On $[0,8]$ we have $|\ell|\le10$, so the change in the exponential costs at most $10\cdot8de^8$. Since $B''$ is positive and decreasing, $D'=B'-B''$ is increasing, and $D'(6)>0$. For $x\ge8$ all arguments $x-j/4$ exceed $6$, so the terms with $D$ have nonnegative derivatives. On $[8,\infty)$ we also have $\ell\le-0.6$ and $e^{tx}\ge30x^2$, where the second inequality holds at $x=8$ and the ratio of its two sides is increasing. By the bounds on $B$ and $B'$ the derivative of the other terms is therefore at least $0.9e^{tx}-77(0.03x^2+2.18x)>0$.

We evaluate this modified form of \eqref{eq:latrow} at $x=x_i$, multiply it by $Q_if_{m-i}$, and sum over $i\le m$. By \eqref{eq:latlinear}, $v\le77$ and $\sum \lambda_j\le1000$ we obtain $[\ell]\le4.996P+27231d$. On the other hand, \eqref{eq:lattail} and $S=cP$ give $[\ell]\ge1-S+P-u(1+\delta_++c)(S-P)-ud\ge1-5S+5P-d$, since $0.32\le u\le1$ and $u(1+\delta_++c)\le u(1.01+2.67\delta_+)\le4$ by $0.6c\le\delta+d$. Thus $0.0002\le1-4.999S\le1-5S+0.004P\le27232d$, a contradiction.

\smallskip\emph{Verification of \eqref{eq:latrow}.} On each of finitely many intervals $[a,b]$ we bound $R''$ from above, so that two inequalities at the endpoints suffice. Put $E(x)=(\sum_{k=0}^{12}(x/8)^k/k!)^8$ and $\epsilon=1/50000$. Then $E\le e^x\le E+\epsilon$, since the omitted series is at most $2/13!$ before taking the eighth power, which amplifies the error by at most $8\cdot3^7$. The intervals will be chosen so that none of the points $j/4$ lies in $(a,b)$. Since $B''$ and $D''$ are decreasing, we have on $(a,b)$
\[
 R''\le M=v(1+\delta_-)B''(a)+\sum\nolimits_{0\le j\le7,\ j/4<b}\lambda_jD''(a-j/4)+u(1+b)(E(b)+\epsilon).
\]
For $z=a,b$ we verify $8(R(z)|_{e^z=E(z)}-\ell(0)\epsilon)\ge M(b-a)^2$ in exact rational arithmetic, which gives $8R(z)\ge M(b-a)^2$. Hence $R(x)-M(x-(a+b)/2)^2/2$ is concave with nonnegative values at the endpoints, which proves \eqref{eq:latrow} on $[a,b]$. To obtain the intervals, we divide $[0,8]$ into intervals of length $1/4$ and, for each row, bisect them until both inequalities hold. This gives the $989$ intervals listed in \texttt{Rule/Tables.lean}. The following table shows where the steps of the argument are found in the Lean package.
\begin{center}\scriptsize
\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}lll@{\qquad}lll@{}}
\toprule
Step & Lean theorem & File in \texttt{Rule} & Step & Lean theorem & File in \texttt{Rule}\\
\midrule
Log-concavity & \texttt{lc} & \texttt{Shape.lean} & Third bound & \texttt{Step.one\_bound} & \texttt{Shift.lean}\\
Convolutions & \texttt{harmonic\_rise}, \texttt{riseW} & \texttt{Rising.lean} & Tail bounds & \texttt{Step.trunc\_law} & \texttt{Truncate.lean}\\
Second weight & \texttt{wc} & \texttt{Weights.lean} & Intervals & \texttt{finite\_safe} & \texttt{Intervals.lean}\\
Mean & \texttt{Step.up\_limit} & \texttt{Trend.lean} & Choice of row & \texttt{select} & \texttt{Rows.lean}\\
Second bound & \texttt{Step.base\_bound} & \texttt{Trend.lean} & Conclusion & \texttt{comparison} & \texttt{Compare.lean}\\
\bottomrule
\end{tabular}
\end{center}

\section{Scope of the formalization}\label{sec:lean}

The results in the following table are proved in Lean~4 (v4.37.0) with Mathlib v4.37.0. The proofs contain no \texttt{sorry} and use only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The file \texttt{Challenge.lean} collects the statements of these results, with the placeholder \texttt{sorry} in place of the proofs. The definitions that they use are in the directory \texttt{OneClock/Statement}, which imports only Mathlib. The script \texttt{lean/scripts/compare.sh} uses \texttt{lake comparator} to check that the proved theorems agree with these statements.

\begin{center}\small
\setlength{\tabcolsep}{4.8pt}
\begin{tabular}{@{}p{0.17\linewidth}p{0.25\linewidth}p{0.50\linewidth}@{}}
\toprule
Result & Name in \texttt{Paper.lean} & Scope of the formalization\\
\midrule
Theorem~\ref{thm:pool} & \texttt{pooling} & in full, for every finite family of clocks\\
Theorem~\ref{thm:back} & \texttt{converse} & in full\\
Theorem~\ref{thm:two} & \texttt{twoInspections} & in full, with orders given as sequences of list labels\\
Theorem~\ref{thm:rel} & \texttt{reliability} & in full, for independent binomial counts\\
Theorem~\ref{thm:lm} & \texttt{engineers} & in full\\
Lemma~\ref{lem:mono} & \texttt{comparison} & in full\\
Theorem~\ref{thm:rest} & \texttt{remaining} & in full, for an order that satisfies Theorem~\ref{thm:pool} as well\\
Lemma~\ref{lem:comp} & \texttt{betaComparison} & in full, by a comparison on a lattice\\
Lemma~\ref{lem:key} & \texttt{latticeComparison} & the lattice inequality \eqref{eq:latgoal} only\\
\bottomrule
\end{tabular}
\end{center}

The following results are not formalized. In Section~1 these are the special cases, the comparison with melded limits and the limit for rare failures after Theorem~\ref{thm:rel}, the extension of Theorem~\ref{thm:lm} to weights that are not integers, the consequence of this theorem for Sudakov's inequality, and the comparison of tails. In Section~\ref{sec:rest} they are the separate continuation of the clocks after Theorem~\ref{thm:rest} and the application to Brownian motion. In Section~\ref{sec:rel} they are the continuous inequality and the monotonicity in Lemma~\ref{lem:key}, and Lemma~\ref{lem:small}. The examples, the remarks and the statements about other work are not formalized either. Theorem~\ref{thm:pool} is formalized as the existence of a suitable random order. The explicit order \eqref{eq:order} occurs only in the proof.

The Lean proof of Lemma~\ref{lem:comp} passes directly from the lattice inequality to the beta laws and does not use the continuous form of Lemma~\ref{lem:key}. It yields Theorem~\ref{thm:lm} for the limit \eqref{eq:soms}. The identification of \eqref{eq:soms} with the Lindstrom--Madden limit for $w_i=1$ and $\alpha\le\frac12$ uses Lemma~\ref{lem:small}, which is proved only in the text.

\end{document}